\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The minimum degree of a twisted variety and cyclic covers of elliptic curves},pdfauthor={Bernardo Quintero}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\FF}{\mathbb F}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}

\newcommand{\OO}{\mathcal O}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Spec}{\operatorname{Spec}}

\title{\bfseries The minimum degree of a twisted variety\\ and cyclic covers of elliptic curves}
\author{Bernardo Quintero\\[-2pt]\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{30 December 2026}
\begin{document}
\maketitle

\begin{abstract}
A projective variety of dimension $g$ is twisted if every linear space of codimension $g$ meets it in finitely many points. For fixed $g$ we show that the smallest possible degree in $\PP^N$ is asymptotic to $g!N$, over every algebraically closed field. Smooth abelian varieties attain the leading constant. We construct them by degenerating cyclic covers of elliptic curves to polygons. Keeping one factor smooth at a time lets us rule out a common curve for every independent choice of $g$ sections. The construction works over all sufficiently large finite fields. It gives a linear bound for the forbidden width in the unbalanced Zarankiewicz problem as a function of the ratio of the logarithms of the two side lengths.
\end{abstract}

\section{Introduction}

A general linear section of complementary dimension consists of finitely many points. Requiring this of \emph{every} such section restricts how a variety can sit in projective space. How much degree does the requirement cost?

For an integral projective variety $X\subset\PP^N$ of dimension $g$, consider the condition
\begin{equation}\label{tw}
 \dim(X\cap\Lambda)=0
 \quad\text{for every linear subspace $\Lambda$ of codimension $g$.}
\end{equation}
We always impose \eqref{tw} over the algebraic closure. This is $1$-twistedness in the terminology of Lim, Nie and Zeng \cite{LNZ}. In particular, B\'ezout bounds the number of distinct intersection points by $\deg X$, uniformly in the test space. Let $\delta_g(N)$ denote the minimum degree of an integral example over a given algebraically closed field. The bounds below are uniform in that field.

\begin{theorem}\label{degree}
Fix $g\ge2$ and $N\ge g$. Let $v$ be the largest positive integer with $\binom{v+g-1}{g}\le N+1-g$. Then
\[
 v^g\ \le\ \delta_g(N)\ \le\ g!(N+1).
\]
For $N+1\ge g+\binom{3g}{g}$ there is a smooth abelian example of degree $g!(N+1)$. In particular
\[
 \delta_g(N)=g!N+O_g(N^{1-1/g}),
\]
and the same asymptotic holds when smoothness is required.
\end{theorem}

For curves the rational normal curve gives $\delta_1(N)=N$, by nondegeneracy. In higher dimension the factorial in Theorem~\ref{degree} already appears in the count of Taylor coefficients at a single smooth point. The main difficulty is to match that count with smooth examples.

Two affine antecedents are the nondegenerate embeddings of Blagojevi\'c, Bukh and Karasev \cite[Theorem~5]{BBK} and the everywhere-finite varieties of Dvir and Lovett \cite[Theorem~2.4]{DL}. A projective construction must control intersections at infinity as well. Lim, Nie and Zeng \cite[Theorem~1.2]{LNZ} construct twisted complete intersections with fixed \emph{codimension} and growing dimension. Here the \emph{dimension} stays fixed as the codimension grows. In this range a nondegenerate complete intersection has degree at least $2^{N-g}$, since each defining equation has degree at least two. Our examples come from complete linear systems on abelian varieties.

\begin{theorem}\label{abelian}
Let $D\ge g\ge2$. Over any algebraically closed field there exist an abelian variety $A$ of dimension $g$ and an ample line bundle $H$ such that
\[
 h^0(A,H)=D,\qquad H^g=g!D,
\]
and the simultaneous zero scheme of \emph{every} $g$ linearly independent sections of $H$ is finite of length $g!D$. If $D>g$ one can take $H$ globally generated. If $D\ge g+\binom{3g}{g}$ one can take $H$ very ample.
\end{theorem}

For a basepoint-free ample system, a \emph{general} tuple of $g$ sections cuts a finite scheme. In Theorem~\ref{abelian} the universal quantifier means that every integral curve imposes at least $D-g+1$ independent conditions. Indeed every independent $r$-tuple, $1\le r\le g$, cuts in the expected dimension. Otherwise further ample cuts would leave positive dimension even after extending the tuple to length $g$.

For general complex polarizations of type $(1,\ldots,1,D)$, Debarre, Hulek and Spandaw \cite[Proposition~2 and Remark~3]{DHS} prove the base locus statement and global generation that give the cases $D=g$ and $D=g+1$, respectively. They trace their proof of Proposition~2 to Birkenhake, Lange and Ramanan. Their product construction controls special coordinate sections, and their degeneration formula \cite[Propositions~16 and 19]{DHS} includes a sum over binary choices of shifts. We use consecutive shifts and a separate open condition for each projection. This lets us handle arbitrary independent sections, even in characteristics dividing $D$.

\begin{theorem}\label{finite}
Fix $D\ge g\ge2$. For every sufficiently large prime power $q$, Theorem~\ref{abelian} holds over $\FF_q$ with the independent-section condition over $\overline{\FF}_q$. Consequently, for each fixed $N$ with $N+1\ge g+\binom{3g}{g}$ and every sufficiently large prime power $q$, there is a smooth geometrically integral twisted $g$-fold in $\PP^N$ over $\FF_q$ of degree $g!(N+1)$.
\end{theorem}

In particular, for each such $N$, $\FF_q^N$ contains $(1-o(1))q^g$ points meeting every affine $(N-g)$-flat in at most $g!(N+1)$ points, with flats allowed over the algebraic closure. The asymptotic minimum degree concerns varieties. The leading constant for intersection sizes of arbitrary point sets is a separate question.

\subsection{An application to Zarankiewicz numbers}

Let $z(m,n;s,t)$ be the largest number of ones in an $m$ by $n$ matrix avoiding an all-one submatrix of $s$ rows and $t$ columns. Fix $s\ge3$ and $a\ge1$. Write $T_s(a)$ for the least integer $t\ge s$ for which $z(\lfloor n^a\rfloor,n;s,t)=\Omega(n^{a+1-1/s})$. The two orientations of the K\H{o}v\'ari--S\'os--Tur\'an bound \cite{KST} give
\[
 z(m,n;s,t)\ll_{s,t}\min\{mn^{1-1/s}+n,\ nm^{1-1/t}+m\}.
\]
In particular $T_s(a)\ge\lceil sa\rceil$. Conlon \cite[Question 1.1]{Conlon} asks for the corresponding order of the edge count throughout the range $a\le t/s$.

\begin{theorem}\label{zar}
Let $s=g+1\ge3$ and $a\ge1$. Take the least integer $j\ge sa$ all of whose prime factors exceed $(g-1)!$, and set
\[
 D=(g-1)j+\left\lceil\frac jg\right\rceil .
\]
Then, uniformly for $1\le m\le n^a$,
\[
 z(m,n;s,g!D+1)\ge (1-o(1))mn^{1-1/s}.
\]
In particular
\begin{equation}\label{slopes}
 \lceil sa\rceil\le T_s(a)\le
 s\,g!\left(g-1+\frac1g\right)a+O_s(1).
\end{equation}
\end{theorem}

The leading coefficients in \eqref{slopes} are $9,56,390,3024$ for $s=3,4,5,6$. For $s=5$ we can replace $390$ by $360$ using a construction of Dumer \cite{Dumer}, as shown in Section~7. Thus $T_s(a)$ grows linearly in $a$ for fixed $s$. The optimal coefficient remains open. Inverting the bound gives a range of $\log_n m$ linear in $t$. The corresponding powers of $t$ in Conlon \cite[Theorem~1.3]{Conlon}, Bukh \cite[Theorem~2(b)]{Bukh} and Chen, Liu, Yang and Ye \cite[Corollary~1.6(ii)]{CLYY} are $1/(s-1)$, $1/(1+2\log s)$ and $1/(2+\log s-1/(s+1))$, respectively, with natural logarithms. The uniform bound in \cite[Theorem~1]{Q} allows $s$ and $a$ to vary with $n$ at the cost of the sufficient condition $t>2^{s+40\sqrt{as}}$. For small fixed $t$, norm graphs \cite{ARS} can give much stronger bounds.

\paragraph{Plan of the proof.}
The determinant in Section~2 detects independence on one elliptic curve. Section~3 shows how the other factors, degenerated to polygons, select consecutive columns of this determinant. Section~4 compares the resulting intersection number with the local lower bound. Section~5 supplies rational examples, including in characteristics dividing the covering degree. Section~6 gives an independent argument over $\CC$. Finally, Section~7 takes graphs of sections and uses the construction of Yekhanin and Dumer to make their differences independent.

\section{Consecutive evaluations on an elliptic curve}

The determinant in the next lemma is a discrete Wronskian, also called a Casoratian. Our argument is a form of the automorphism determinant criterion used in subspace designs \cite[Lemma 3.3]{GXY}. It handles automorphisms of finite order in arbitrary characteristic.

\begin{lemma}\label{orbit}
Let $E$ be an elliptic curve over an algebraically closed field, $P$ a point of exact order $D$, and $M$ a line bundle of degree $D$. If $F_1,\ldots,F_g\in H^0(E,M)$ are linearly independent, then for general $t\in E$ every $g$ consecutive columns of the matrix with columns $C_b(t)$ are independent, where
\[
 C_b(t)=\big(F_1(t+bP),\ldots,F_g(t+bP)\big)^{\mathsf T},
 \qquad b\in\ZZ/D\ZZ .
\]
Trivializations can be chosen separately for the columns.
\end{lemma}

\begin{proof}
Evaluation of the whole $D$-dimensional system on the orbit is an isomorphism for general $t$. A nonzero kernel would imply
\[
 M\simeq\OO_E\left(\sum_{b=0}^{D-1}[t+bP]\right).
\]
This degree-$D$ class varies by multiplication by $D$ on $E$, a finite nonconstant map even when inseparable. Consequently the full $g$ by $D$ matrix has rank $g$ over the function field of $E$.

Use one rational trivialization of $M$ evaluated at translated arguments. If the first $g$ columns were dependent, let $m<g$ be the first index for which $C_m$ is in the span of its predecessors, starting at zero. The first column is nonzero. Translate the relation by $P$ to express $C_{m+1}$ in the span of $C_1,\ldots,C_m$, hence in the original span. Iteration would put every column in a space of dimension at most $m$, a contradiction. Translate the conclusion, then intersect the finitely many dense opens.
\end{proof}

\section{A product of cyclic covers}

Let $k$ be algebraically closed, with arbitrary characteristic. Write $G=\ZZ/D\ZZ$ as a constant group scheme. We start with one curve. A nodal cubic $B_0$ admits a cyclic \'etale cover $X_0$ consisting of a polygon of $D$ projective lines. Map each line by normalization and identify $\infty$ on one line with $0$ on the next, using coordinates in which $0,\infty$ map to the node. This finite morphism induces isomorphisms on completed local rings at every point, including the nodes. Rotation of the polygon acts freely and makes the cover a $G$-torsor.

Smooth $B_0$ over $R=k[[u]]$ by the projective Weierstrass cubic $B$ with equation and section
\[
 Y^2Z+XYZ=X^3+u Z^3,\qquad O=[0:1:0].
\]
Its discriminant is $-u-432u^2$. The tangent cone at the special node is $y(y+x)$, with distinct factors also in characteristic two. The equivalence for finite \'etale covers over a proper scheme over a henselian local ring \cite[Tag 0A48]{Stacks} lifts the polygon to $f:X\to B$, with its $G$-action and torsor identity. Connectedness of the geometric generic fibre follows by semicontinuity from $h^0(X_0,\OO)=1$. This fibre is smooth of genus one by \'etaleness and Riemann--Hurwitz. Choosing an origin over $O$ makes the map an isogeny, with rotation given by translation by a point of exact order $D$. Write $\sigma$ for the generator.

Put $M=f^*\OO_B(O)$. On $X_0$ this has degree one on each component. A section is uniquely specified by its values in the $D$ node fibres, by linear interpolation on each component. The normalization sequence gives $h^1=0$. On the smooth elliptic fibre we also have $h^0=D$ and $h^1=0$. Thus sections form a free $R$-module of rank $D$ commuting with base change. Lift a section whose values are supported on the node labelled zero, with nonzero value there. Its translates
\[
 e_a=(\sigma^{-a})^* e_0,\qquad a\in G,
\]
form a basis by Nakayama, using the natural deck linearization. On the special component between nodes $\ell,\ell+1$, only $e_\ell,e_{\ell+1}$ can be nonzero. Their values give homogeneous coordinates on that component, also at its endpoints.

\subsection{The invariant system}

Over $S=\Spec k[[u_1,\ldots,u_g]]$ use $g$ copies of this family, the $i$-th pulled back by $u\mapsto u_i$. Use subscripts $i$ for their data and write $\mathcal X=\prod_S X_i$. For the exterior product of the bundles $M_i$ consider the invariant sections under
\[
 K=\{(a_1,\ldots,a_g)\in G^g:\textstyle\sum_i a_i=0\}.
\]
The tensor product basis is permuted by $K$, with orbits indexed by the sum of its labels. The invariant sections form a free module $V$ with basis
\begin{equation}\label{basis}
 v_a=\sum_{\ell_1+\cdots+\ell_g=a}
 e_{1,\ell_1}\otimes\cdots\otimes e_{g,\ell_g},
 \qquad a\in G .
\end{equation}
This description commutes with base change, since invariance just means equality of coefficients on an orbit. It uses no division by the group order.

For $1\le i\le g$ impose the following condition on geometric fibres. For every $g$-dimensional subspace $U\subseteq V$, the image in $X_i$ of the common zero set of $U$ has dimension at most zero. This is open on $S$. Indeed the zero incidence in $\mathcal X\times_S\Gr_S(g,V)$ is closed. Its projection to $X_i\times_S\Gr_S(g,V)$ is closed by properness. The locus where this image has fibre dimension at least one over the Grassmannian is closed, and the Grassmannian is proper over $S$. These images describe the required condition on geometric points, since existence of a point over an algebraically closed extension is unchanged by further algebraically closed extensions.

\subsection{One smooth factor at a time}

Test this open condition at a geometric generic point of the $i$-th coordinate axis of $S$. Thus $X_i$ is a smooth elliptic curve, with generator $\sigma_i$ given by translation by $P$, while all other factors are polygons. Fix a $g$-space $U$ and take a basis $u_r=\sum_a c_{ra} v_a$, $1\le r\le g$. On the smooth factor the corresponding sections
\[
 F_r=\sum_a c_{ra}e_{i,a}
\]
are independent. Form $C_b(t)$ from them as in Lemma~\ref{orbit}, identifying fibres along the orbit by the deck action.

Choose any point on each polygon. On polygon $j\ne i$ let its two possible nonzero coordinates be $b_j,c_j$ at labels $\ell_j,\ell_j+1$. Write $\ell=\sum_{j\ne i}\ell_j$ and
\[
 \prod_{j\ne i}(b_j+c_j T)=\sum_{a=0}^{g-1}P_a T^a.
\]
This polynomial is nonzero, even if some chosen points are nodes. By \eqref{basis} the evaluation column of $u_1,\ldots,u_g$ at these points and $t\in X_i$ is
\begin{equation}\label{consecutive}
 \sum_{a=0}^{g-1} P_a C_{\ell+a}(t)
\end{equation}
up to common fibre trivialization. In fact the coefficient at $e_{i,b}(t)$ in row $r$ for the term indexed by $a$ is $P_a c_{r,b+\ell+a}$, since $e_{i,b}(\sigma_i^m t)=e_{i,b-m}(t)$ after identification.

For general $t$ every one of the finitely many blocks of $g$ consecutive columns is independent, by Lemma~\ref{orbit}. Thus \eqref{consecutive} cannot vanish, simultaneously for all choices of the polygon points. The open in $X_i$ may depend on $U$. This suffices, since we only have to preclude domination for each fixed $U$.

It follows that the $i$-th open condition on $S$ holds at the generic point of its axis. Each of the $g$ opens therefore contains the generic point of the integral base $S$. There, over an algebraic closure, all projections of the common zero set of any $U$ are finite. The set itself is finite, since it lies in the product of these projections.

If $D>g$ the system is also globally generated at the geometric generic point of $S$. This can be checked on the fully nodal fibre. For a point on the product the vector of values of \eqref{basis} consists, up to cyclic shift, of the coefficients of $\prod_{j=1}^g(b_j+c_j T)$ modulo $T^D-1$. A nonzero polynomial of degree at most $g<D$ remains nonzero. Generation is open by properness.

\subsection{The quotient and the degree}

We have obtained smooth elliptic curves $X_i$ with marked points of exact order $D$, over an algebraically closed extension of $k$. The same configuration exists over $k$. Indeed the curves, points, quotient isogenies, bundles and section frames are finitely presented data. They spread out over a finitely generated $k$-subalgebra of this extension. After shrinking we retain the stated orders, smooth elliptic fibres, bases, the no-curve condition and generation when $D>g$, by the preceding open conditions. A closed point of the nonempty base has residue field $k$. Equivalently one can use the finite type locus of smooth Weierstrass cubics with points of exact order $D$.

On such a smooth product put
\[
 A=(X_1\times\cdots\times X_g)/K,\qquad
 \pi:A\longrightarrow B_1\times\cdots\times B_g.
\]
A quotient of an abelian variety by a finite subgroup of translations is an abelian variety. Here $\pi$ is the remaining degree-$D$ isogeny induced by the product of the $f_i$. Set $H=\pi^*(\boxtimes_i\OO_{B_i}(O_i))$. It is ample, and $H^g=g!D$ by the projection formula. Descent of sections identifies $H^0(A,H)$ with the $D$-dimensional invariant space \eqref{basis}. Finiteness of common zero sets and global generation descend along the surjective finite quotient. A finite zero scheme of $g$ sections is a complete intersection on the smooth $g$-fold. Its length is $H^g$ by intersection theory. In particular the scheme cannot be empty. This proves Theorem~\ref{abelian} apart from very ampleness.

\section{The factorial constant}

The same local observation gives the universal lower bound and, by positivity at every point of the constructed varieties, yields smooth embeddings.

\begin{lemma}\label{jets}
Let $g\ge1$. Over an algebraically closed field, let $L$ be an ample line bundle on an integral projective $g$-fold $Y$. Suppose $V\subseteq H^0(Y,L)$ has dimension $D$ and any $g$ independent members have finite common zero scheme. If $v\ge1$ satisfies $\binom{v+g-1}{g}\le D-g$, then at every smooth closed point $x\in Y$ we have
\[
 L^g\ge v^g,\qquad \varepsilon(L;x)\ge v,
\]
where $\varepsilon$ is the Seshadri constant.
\end{lemma}

\begin{proof}
Vanishing to order at least $v$ at $x$ imposes at most $\binom{v+g-1}{g}$ linear conditions. Choose $g$ independent sections vanishing to this order. On the blow-up $\rho:\widetilde Y\to Y$ at $x$, they give sections of
\[
             B=\rho^*L-vE,\qquad E=\rho^{-1}(x)\simeq\PP^{g-1}.
\]
An integral curve not contained in $E$ cannot be contained in their common zero set, since its image would be a common curve downstairs. Thus $B$ has nonnegative degree on every curve not contained in $E$. On $E$ its restriction is $\OO_E(v)$. Consequently $B$ is nef, which gives the Seshadri bound. Its top intersection is nonnegative. As $\rho^*L$ is trivial on $E$ and $\OO_E(E)=\OO_E(-1)$, this says $0\le B^g=L^g-v^g$. This argument uses smoothness only at $x$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{abelian}]
If $D\ge g+\binom{3g}{g}$ take $v=2g+1$ in Lemma~\ref{jets}. The Seshadri constant exceeds $2g$ at every point. Thus $K_A+H$ is very ample, by \cite[Proposition 5.1.19(iii)]{Laz} in characteristic zero and \cite[Corollary 3.2(iii)]{MS} in positive characteristic. Since $K_A$ is trivial, this is the required assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{degree}]
A twisted $g$-fold is nondegenerate. Otherwise it lies in a hyperplane and cutting further by $g-1$ hyperplanes leaves positive dimension. Its coordinate sections thus give $D=N+1$ independent sections of the hyperplane bundle to which Lemma~\ref{jets} applies at a smooth point. This proves the lower bound, since $v^g=g!N+O_g(N^{1-1/g})$ by the definition of $v$.

Conversely use Theorem~\ref{abelian} with $D=N+1$. The globally generated ample bundle defines a finite morphism to its image in $\PP^N$, since its restriction to a positive-dimensional fibre could not be both trivial and ample. The image has degree at most $g!D$ and satisfies \eqref{tw}, as can be seen by pulling back any independent $g$ linear equations. For $D$ in the stated very ample range the image is smooth of degree exactly $g!D$.
\end{proof}

\paragraph{Using the remaining conditions.}
One need not discard the unused Taylor coefficients. At distinct smooth closed points prescribe orders $v_i\ge1$ with $\sum_i\binom{v_i+g-1}{g}\le N+1-g$. Blowing up those points simultaneously gives $\delta_g(N)\ge\sum_i v_i^g$, since the exceptional divisors are disjoint. For example, let $K=g!(N+1-g)$, let $P(t)=t(t+1)\cdots(t+g-1)$ and take $v$ as in Theorem~\ref{degree}. Choose $w\ge0$ maximal with $P(w)\le K-P(v)$, omitting the second point when $w=0$. Then
\[
 \delta_g(N)\ge v^g+w^g
 \ge K-\binom g2 K^{1-1/g}-O_g\big(K^{(1-1/g)^2}\big).
\]
Indeed $P(v)-v^g=\binom g2 v^{g-1}+O_g(v^{g-2})$ and $v\le K^{1/g}$. The remainder $R=K-P(v)$ is smaller than $P(v+1)-P(v)=O_g(K^{1-1/g})$. Now $R-w^g<P(w+1)-w^g=O_g((1+R)^{1-1/g})$.

\section{Examples over finite fields}

\begin{proof}[Proof of Theorem~\ref{finite}]
We first describe the open condition that the parameters must satisfy. Over a reduced base $S$, let $p_i:X_i\to S$ be smooth elliptic curves with marked points $T_i$ of exact order $D$ in every geometric fibre. Then $[D]T_i=0$ as sections by reducedness and separatedness. The $D$ disjoint translates of the origin form a constant finite \'etale subgroup, even in characteristic dividing $D$. Quotient by this subgroup to obtain $f_i:X_i\to B_i$ and put $M_i=f_i^*\OO_{B_i}(O_i)$, where $O_i$ denotes the zero section. These isogenies commute with base change.

Each $\mathcal E_i=(p_i)_*M_i$ is locally free of rank $D$ and commutes with base change, since the first cohomology vanishes on the fibres. The sections of the exterior product form $\mathcal E=\bigotimes_i\mathcal E_i$ by the K\"unneth formula. Form the single homomorphism of bundles
\[
  \Phi:\mathcal E\longrightarrow\bigoplus_{\tau\in K}\mathcal E,
       \qquad u\longmapsto(\tau u-u)_{\tau\in K}.
\]
On a geometric fibre, take a general orbit on each factor. By the full-orbit evaluation in Lemma~\ref{orbit}, the translates of the section with values $(1,0,\ldots,0)$ on that orbit form a basis. The orbit sums in \eqref{basis} now give $\dim\ker\Phi_s=D$ at every geometric point $s$ of $S$. The rank of $\Phi$ is therefore constant. Since $S$ is reduced, its kernel is a subbundle whose formation commutes with arbitrary base change. We needed a cyclic basis only on each geometric fibre.

Apply the proper Grassmannian argument of Section~3 to this kernel. The absence of a common curve is open, as is global generation when $D>g$. The product construction gives simultaneous nonemptiness over every algebraically closed field if all geometric markings are available. The argument for very ampleness applies on this same open set.

We need a geometrically integral parameter space defined over the ground field, meeting this open. We describe the choice to include extensions of every fixed characteristic. If $M>3$ is invertible, the modular curve $Y_1(M)$ classifying elliptic curves with a point of exact order $M$ is smooth and affine with geometrically integral fibres over $\ZZ[1/M]$ \cite[Theorem 8.2.1]{DI}. Choose an auxiliary integer $b>3$ coprime to $D$. In characteristics prime to $bD$, take $M=bD$ and multiply the marked point by $b$. This reaches every geometric marking of order $D$. In fact multiplication by $b$ is invertible on the $D$-part, and we may add a point of exact order $b$ to this lift. For primes dividing $b$ take an auxiliary $b'>3$ coprime to $bD$ in place of $b$. This also handles $D=2,3$ without fine moduli at small levels.

For each prime $p$ dividing $D$ write $D=p^e m$ with $p\nmid m$. Choose $b>3$ prime to $pm$ and put $M=bm\ge4$. The curve $Y_1(M)_{\FF_p}$ is geometrically connected, and its prime-to-$p$ marking gives a representable finite \'etale surjective cover of the stack of elliptic curves. Add an Igusa structure of level $p^e$ on this modular curve. Katz and Mazur \cite[Corollary~12.6.2(1)--(2)]{KM} give smoothness and geometric connectedness of the Igusa curve. Thus the nonempty ordinary open is reduced and geometrically integral. The auxiliary marking also handles $p^e=2$.

The data on that open give an elliptic curve $E$, a point $P$ of exact order $M$ and a generator $Q$ of the kernel of the iterated Verschiebung $V^e:E^{(p^e)}\to E$. Use the curve and point
\[
 X=E^{(p^e)},\qquad T=Q+F^e([b]P),
\]
where $F^e$ denotes relative Frobenius iterated $e$ times. The summands have coprime orders $p^e$ and $m$ on each geometric fibre. Thus $T$ has exact order $D$ there and $[D]T=0$ over the reduced base. Every geometric marking of order $D$ arises this way. Its curve is ordinary and over an algebraically closed field admits an inverse Frobenius twist. Its $p^e$-part generates $\ker V^e$ since $F^e V^e=[p^e]$ and relative Frobenius is injective on geometric points. The prime-to-$p$ part lifts through $F^e$ to a point of order $m$, obtained as $[b]P$ by the preceding argument, also when $m=1$.

In each case take the $g$-fold product of the parameter curve. This is a geometrically integral $g$-fold. The preceding coverage of all geometric markings shows that the good open $U$ is nonempty. It remains to make the lower bound on the field size independent of the characteristic.

Over $\ZZ[1/(bD)]$ start with $S=Y_1(bD)^g$ and choose a nonempty principal open in $S_{\QQ}$ contained in $U_{\QQ}$. Clear denominators and invert finitely many further primes so that this open spreads to $W\subseteq U$. Indeed the excluded intersection with $S\setminus U$ has constructible image missing the generic point of the base. Take a projective closure of $W_{\QQ}$ and spread out the pair consisting of the closure and its boundary. After excluding finitely many more primes the closures have geometrically integral fibres of dimension $g$ and the boundary fibres have dimension at most $g-1$. Here we use openness of geometric integrality after generic flatness for the projective family, and upper semicontinuity of fibre dimension for the boundary. Degrees in a fixed embedding are bounded by the fixed equations. The Lang--Weil estimates \cite[Theorem~1 and Lemma~1]{LW} on the closures and boundaries give
\[
             |W(\FF_q)|=q^g+O_{g,D}(q^{g-1/2})
\]
uniformly at these primes. At each remaining prime apply the same estimates to the nonempty good open on the corresponding parameter space over $\FF_p$, using the auxiliary level or the Igusa curve when required. Taking the maximum of finitely many thresholds proves existence for every sufficiently large $q$.

At a rational parameter, the quotient and its line bundle are defined over $\FF_q$. Ampleness, global generation and very ampleness in their stated ranges descend from the algebraic closure by faithful flatness and base change for sections. This proves Theorem~\ref{finite} upon taking $D=N+1$ for the embedding.

\end{proof}

We record point estimates that also apply below the embedding threshold. Write $Y=\prod_i B_i$ and $M=\boxtimes_i\OO_{B_i}(O_i)$, so that $\pi:A\to Y$ has degree $D$ and $H=\pi^*M$. Then for every nonzero global section $u$ of $H$ defined over $\FF_q$ we have
\begin{equation}\label{points}
 |A(\FF_q)|=q^g+O_g(q^{g-1/2}),\qquad
 |Z(u)(\FF_q)|=O_{g,D}(q^{g-1}).
\end{equation}
Indeed, $\pi$ intertwines the endomorphisms $F_q-1$ on $A$ and $Y$, where $F_q$ is the $q$-power Frobenius. These are separable isogenies, so cancelling $\deg\pi$ gives equality of the two kernel sizes. The first estimate follows from the Hasse bound on the elliptic factors. For the second, embed $Y$ by $M^{\otimes3}$, the Segre embedding of a product of plane cubics. The image of the divisor $Z(u)$ has dimension $g-1$ and its reduced degree is at most
\[
  (3M)^{g-1}\cdot\pi_*[Z(u)]=(3H)^{g-1}\cdot H=3^{g-1}g!D .
\]
In each affine chart a variety of dimension $j$ and degree $\Delta$ has at most $\Delta q^j$ rational points, even when its components are defined over an extension. Indeed, on each positive-dimensional component choose a nonconstant coordinate and slice at its $q$ rational values. B\'ezout and induction give the claim, with the sum of degrees understood for reducible sets. There are only $3^g$ charts and each fibre of $\pi$ has at most $D$ points. In the embedded case, removing one hyperplane section now gives the asserted affine set. Take the projective closure of each test flat and apply B\'ezout.

\section{An independent complex argument}\label{complex}

Here we prove the finite-intersection assertion on a general complex polarized abelian variety of type $(1,\ldots,1,D)$. The argument replaces consecutive translates by derivatives. In particular it gives simultaneous very ampleness for $D>2^g$, using \cite[Corollary 25]{DHS}.

Put $J=\operatorname{diag}(D,1,\ldots,1)$ with entries $d_i$. Choose $\tau_1,\ldots,\tau_g$ in the upper half-plane algebraically independent over $\QQ$. For $j>1$ set $B_{1j}=B_{j1}=1$, with all remaining entries zero. Take periods and coordinates
\[
 \Omega_\epsilon=\operatorname{diag}(\tau_i)+\epsilon B,\qquad
 A_\epsilon=\CC^g/(J\ZZ^g+\Omega_\epsilon\ZZ^g),\qquad
 z=Jx+\Omega_\epsilon y .
\]
Here $(x,y)$ are marked real coordinates modulo $\ZZ^{2g}$. We use real $\epsilon$ approaching zero with the $g+1$ parameters algebraically independent together. Such choices exist by countability. The polarization is the pullback of the principal theta bundle for periods $(I,\Omega_\epsilon)$ under the natural isogeny of degree $D$. Its type is given by the diagonal entries of $J$ \cite{BL}.

\subsection{A projection of nonzero degree}

For each such parameter every integral curve in $A_\epsilon$ maps onto the first real two-torus by
\[
 (x,y)\longmapsto Dx_1+\tau_1 y_1\bmod(D\ZZ+\tau_1\ZZ).
\]
The map need not be holomorphic. To show surjectivity, integrate on the normalization of the curve, writing $\langle\alpha,\beta\rangle=\int\alpha\wedge\beta$ for the pullbacks of forms. The pairings of the $dx_i,dy_i$ are integral. The equations
\[
 0=\langle dz_i,dz_j\rangle,\qquad
 dz_i=d_i\,dx_i+\tau_i\,dy_i+\epsilon\sum_k B_{ik}\,dy_k\qquad (i\ne j)
\]
hold because both differentials are holomorphic on a curve. Treating them as polynomial identities over $\QQ$, compare the coefficients of $1,\tau_i\tau_j,\tau_j,\tau_i$. They give
\[
 \langle dx_i,dx_j\rangle=\langle dy_i,dy_j\rangle=
 \langle dx_i,dy_j\rangle=\langle dx_j,dy_i\rangle=0 .
\]
Write $a_i=\langle dx_i,dy_i\rangle$. The coefficient of $\epsilon$ for the pair $(1,j)$ gives $Da_1=a_j$ for all $j>1$. Since the normalization map into $A_\epsilon$ is nonconstant, we have
\[
 0<\frac{\mathrm i}2\sum_i\langle dz_i,d\overline z_i\rangle
       =\sum_i d_i\operatorname{Im}(\tau_i)a_i .
\]
Thus $a_1>0$. This is the topological degree of the map to the first two-torus, which proves surjectivity.

\subsection{The limiting Wronskian}

A basis of sections in these coordinates is given by the theta series
\[
 F_r(z,\epsilon)=\sum_{\nu\in\ZZ^g+(r/D)e_1}
 \exp(\pi\mathrm i\,\nu^{\mathsf T}\Omega_\epsilon\nu+
                2\pi\mathrm i\,\nu^{\mathsf T}z),
 \qquad 0\le r<D.
\]
Indeed their multipliers are trivial for $J\ZZ^g$ and equal to
$\exp(-\pi\mathrm i\,n^{\mathsf T}\Omega_\epsilon n-2\pi\mathrm i\,n^{\mathsf T}z)$
for translation by $\Omega_\epsilon n$, by reindexing. The series have disjoint Fourier supports and the space has dimension $D$ by Riemann--Roch and vanishing.

Write $z=(t,w)$ and $F_r(z,0)=f_r(t)\Theta(w)$ by factoring the sum. Here $f_r$ uses frequencies in $\ZZ+r/D$, and $\Theta$ is the product of $g-1$ usual one-variable theta functions. With $\partial=\sum_{j=2}^g\partial_{z_j}$, we have
\begin{equation}\label{simple}
 \big(\Theta(w),\partial\Theta(w),\ldots,\partial^{g-1}\Theta(w)\big)\ne0
 \quad\text{for every $w$.}
\end{equation}
Each factor has simple zeros as a degree-one section on an elliptic curve. Along the line $w+u(1,\ldots,1)$ the order at $u=0$ is exactly the number of vanishing factors.

Expansion of the mixed term $\exp(2\pi\mathrm i\,\epsilon\nu_1\sum_{j>1}\nu_j)$ gives
\begin{equation}\label{expand}
 F_r((t,w),\epsilon)=\sum_{k=0}^{g-1}
 \frac{\epsilon^k f_r^{(k)}(t)\,\partial^k\Theta(w)}
 {(2\pi\mathrm i)^k k!}+O(|\epsilon|^g).
\end{equation}
This is uniform on compact sets of lifts, by Gaussian decay, since the first $g$ derivatives of the mixed term for real $\epsilon$ are bounded by polynomials in the frequencies.

Suppose that for a sequence $\epsilon_n\to0$ of the chosen parameters there is a $g$-space vanishing along a curve $C_n$. Choose orthonormal rows in the coefficient space for a basis of this $g$-space and pass to a subsequence so the matrices $B_n$ of coefficients converge to $B_*$ with orthonormal rows. The entries of $B_* (f_r)_r$ are independent holomorphic functions by the Fourier supports. Their Wronskian is nonzero at some $t_0$. For instance one can choose a basis with distinct initial Taylor orders at a point by elimination. The initial Wronskian coefficient is then nonzero by the Vandermonde determinant of those orders.

By the projection argument choose a point on each $C_n$ above the fixed class of $t_0$. Lift using fixed $x_1,y_1$ with $Dx_1+\tau_1 y_1=t_0$ and bounded representatives for the other coordinates. Its \emph{complex} first coordinate is $t_n=t_0+\epsilon_n\sum_{j>1}y_j$, which tends to $t_0$. After a subsequence $w_n\to w_*$. The $g$ by $g$ matrix with columns $B_n(f_r^{(k)}(t_n))_r$, $0\le k<g$, has uniformly bounded inverse for large $n$. Apply $B_n$ to \eqref{expand} at these actual lifts, and multiply by this inverse. Since the left side vanishes,
\[
 \partial^k\Theta(w_n)=O(|\epsilon_n|^{g-k})\qquad(0\le k<g).
\]
This contradicts \eqref{simple} at $w_*$. In particular the argument needs no convergence of the curves.

This proves existence in the indicated period family. To pass to general members, work first on a fine moduli cover with full level $n\ge3$ prime to $2D$. Keep also a symmetric representative of the polarization rigidified along the zero section. Such representatives form a finite cover, since they are a torsor under the two-torsion of the dual abelian scheme. On this cover there is a universal line bundle and the proper Grassmannian incidence of Section~3 makes the failure locus closed. It is saturated over the coarse moduli space. Indeed the property is independent of level and any two representatives differ by a degree-zero twist, hence by a translation since the polarization is an isogeny. The finite surjective map to the coarse space is closed, so the failure locus descends to a proper closed subset. The moduli space of this type over $\CC$ is irreducible by the Siegel space parametrization \cite{BL}. The assertion therefore holds on a dense open, simultaneously with generic very ampleness when $D>2^g$.

\section{The unbalanced rectangle bound}

The restriction on small prime factors of the extension degree is due to Yekhanin and Dumer \cite[Lemmas 8--10 and Remark 11]{YD}. We give the argument to specify the dependence on the growing alphabet, using blocks of norm coordinates for rounding.

\begin{lemma}\label{code}
Let $g\ge2$, let $j\ge1$ have no prime factor at most $(g-1)!$, and let $q$ have characteristic greater than $g-1$. In the affine space $\FF_q^D$ with $D=(g-1)j+\lceil j/g\rceil$ there are $q^j$ points any $g+1$ of which are affinely independent.
\end{lemma}

\begin{proof}
Identify $K=\FF_{q^j}$ with $\FF_q^j$ in a fixed basis. Divide the $j$ coordinates into blocks of size $g$, padding the last block with zeros. Using a basis of $\FF_{q^g}$, take the norm to $\FF_q$ in each block. The resulting map $P$ has homogeneous polynomial coordinates of degree $g$ and $P(v)\ne0$ for $v\ne0$. Use the points
\[
 u(x)=\big(x,x^2,\ldots,x^{g-1},P(x)\big),\qquad x\in K.
\]
Suppose $g+1$ distinct arguments admit a nonzero affine dependence with coefficients $a_i\in\FF_q$. The moment equations of orders $0$ through $g-1$ force all $a_i$ to be nonzero by Vandermonde. Apply an affine change of the arguments over $K$ sending the last two to $1,0$. The moment equations are preserved by the binomial formula. With $e=g-1$, the remaining arguments satisfy
\[
 \sum_{i=1}^e a_i y_i^k=-a_g\qquad (1\le k\le e).
\]
The Jacobian determinant is $e!\prod_i a_i\prod_{i<l}(y_l-y_i)\ne0$. Hence the solution is isolated. B\'ezout bounds the number of isolated geometric solutions by $e!$, even if there are positive-dimensional components \cite[Lemma~8]{YD}. The $q$-power Frobenius orbit has length at most $e!$ and dividing $j$. It must have length one. Thus all original arguments lie on an $\FF_q$-line $z+t v$ with $v\ne0$.

The moments of the line parameters $t$ vanish in the dependence through order $g-1$. The coefficient of $t^g$ in $P(z+t v)$ is $P(v)\ne0$. Applying the original dependence on the norm coordinates gives vanishing of the $g$-th moment as well. This contradicts Vandermonde on $g+1$ distinct line parameters.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{zar}]
For the indicated $D$ take the variety and line bundle of Theorem~\ref{finite} over sufficiently large prime fields $\FF_q$. We take $q>g-1$, so the characteristic condition in Lemma~\ref{code} holds. By \eqref{points} we have $|A(\FF_q)|=q^g+O_g(q^{g-1/2})$. Identify the space of sections with $\FF_q^D$. Use the $q^j$ points of Lemma~\ref{code} as sections. As columns take all pairs $(x,y)$ where $x\in A(\FF_q)$ and $y$ belongs to the one-dimensional rational fibre of $H$ at $x$. Each section gives its graph and thus has exactly $|A(\FF_q)|$ ones.

For any $s$ rows, subtract the first section from the others. The $g$ differences are independent, so their common zero scheme has length $g!D$. There can be at most $g!D$ common columns. This uses the universal intersection property directly, without any random selection or loss of rows.

For a prescribed column count $n$, take the least prime $q\ge n^{1/s}$. Then $q\sim n^{1/s}$ by the prime number theorem. We have $q^j\ge n^a$, and the number of columns is $(1+o(1))n$. Take any $m$ rows and either pad with zero columns or retain the $n$ heaviest columns. The resulting weight is at least $(1-o(1))mn^{1-1/s}$ uniformly. Finally $j=sa+O_s(1)$ because one can take integers congruent to one modulo the product of the primes up to $(g-1)!$. This proves \eqref{slopes}.
\end{proof}

\paragraph{A smaller coefficient for five rows.}
Dumer \cite[Theorem~$4'$, equation (28), p.~49 of the Russian original]{Dumer} gives, for each prime power $q\ge5$ and integer $\ell\ge1$, a linear code over $\FF_q$ of length $3q^{5\ell}$, redundancy at most $15\ell+5$ and minimum distance at least six. Thus any five columns of a parity-check matrix are independent. A linear functional chosen uniformly at random is nonzero on an expected $3(1-1/q)q^{5\ell}$ columns. Fix one retaining at least $q^{5\ell}$ columns and scale each retained column to have functional value one. They now lie in an affine space of dimension at most $15\ell+4$ and any five are affinely independent.
Taking $\ell=\lceil a\rceil$ and $D=15\ell+4$, the preceding graph construction gives
\begin{equation}\label{five}
                     T_5(a)\le 360\lceil a\rceil+97.
\end{equation}
The explicit parameters here allow us to fix $\ell$ before sending the alphabet size to infinity.

\paragraph{Rounding the extension degree.}
There is an alternative rounding. Take $j\ge sa-1$ satisfying the same prime restriction and put $D'=1+(g-1)j+\lceil j/g\rceil$. Use the code in a complement of a single nonzero section $u_0$ and include all $q$ translates by multiples of $u_0$. Discard the points where $u_0$ vanishes. This removes $O_{g,D'}(q^{g-1})$ arguments by \eqref{points}. Two different shifts of a row never agree on the remaining points. If the underlying rows are distinct, their affine independence survives the shifts by projection onto the complement. Thus $g!D'+1$ is also a sufficient width, with the same coefficient in the edge count.

When $a$ is modest and $g$ is large the restriction on prime factors can be expensive. A bound with no such restriction follows by using $j=\lceil sa\rceil-1$, replacing the norm blocks by the entire last power $x^g$ and using shifts. Affine independence is immediate from Vandermonde on $1,x,\ldots,x^g$ over $\FF_{q^j}$. Consequently
\[
 T_s(a)\le 1+g!\big(1+g(\lceil sa\rceil-1)\big).
\]
This version is linear with explicit coefficients for every $s$ and $a$.

\subsection{Two limitations of this construction}

For ordinary graph rows required to have every $s$ points affinely independent in $\FF_q^D$, homogenizing the rows gives the columns of a parity-check matrix with no dependence of size at most $s$. With $M\ge s$ rows and $\tau=\lfloor s/2\rfloor$, counting syndromes of errors of weight at most $\tau$ gives
\[
 \sum_{i=0}^\tau\binom Mi(q-1)^i\le q^{D+1}.
\]
Thus $M=\Omega(q^j)$ requires $D\ge\tau(j+1)-1$ as $q\to\infty$. Independently, Lemma~\ref{jets} charges a leading factor $g!$ in the intersection degree whenever every independent $g$-tuple must cut properly. An argument imposing both conditions and using the entire degree as an upper bound for the number of rational common points therefore has limited room to approach the conjectured slope $s$. This is a restriction on a method. In particular, no conclusion about the balanced exponent for $K_{4,4}$ follows.

\paragraph{Use of AI.} The author used AI in developing the arguments, checking the literature, testing examples and editing the exposition. The author takes responsibility for the mathematical claims and the final text.


\begin{thebibliography}{99}
\setlength{\itemsep}{1pt plus .5pt minus .5pt}
\bibitem{ARS} N.~Alon, L.~R\'onyai and T.~Szab\'o, Norm-graphs: variations and applications, \emph{J. Combin. Theory Ser. B} \textbf{76} (1999), 280--290. \printdoi{10.1006/jctb.1999.1906}.
\bibitem{BL} C.~Birkenhake and H.~Lange, \emph{Complex Abelian Varieties}, second edition, Grundlehren \textbf{302}, Springer, 2004. \printdoi{10.1007/978-3-662-06307-1}.
\bibitem{BBK} P.~V.~Blagojevi\'c, B.~Bukh and R.~Karasev, Tur\'an numbers for $K_{s,t}$-free graphs: topological obstructions and algebraic constructions, \emph{Israel J. Math.} \textbf{197} (2013), 199--214. \printdoi{10.1007/s11856-012-0184-z}. \arx{1108.5254v3}.
\bibitem{Bukh} B.~Bukh, Extremal graphs without exponentially small bicliques, \emph{Duke Math. J.} \textbf{173} (2024), 2039--2062. \printdoi{10.1215/00127094-2023-0043}. \arx{2107.04167}.
\bibitem{CLYY} Q.~Chen, H.~Liu, Y.~Yang and K.~Ye, Random algebraic constructions for extremal and Ramsey problems, \arx{2510.07997v3} (2026).
\bibitem{Conlon} D.~Conlon, Some remarks on the Zarankiewicz problem, \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{173} (2022), 155--161. \printdoi{10.1017/S0305004121000475}. \arx{2007.12816v3}.
\bibitem{DHS} O.~Debarre, K.~Hulek and J.~Spandaw, \href{https://perso.imj-prg.fr/wp-content/uploads/debarre-pub/27.pdf}{Very ample linear systems on abelian varieties}, \emph{Math. Ann.} \textbf{300} (1994), 181--202. \printdoi{10.1007/BF01450483}. \arx{alg-geom/9306004}.
\bibitem{DI} F.~Diamond and J.~Im, \href{https://www.math.mcgill.ca/darmon/courses/16-17/mf/Diamond-Im.pdf}{Modular forms and modular curves}, in \emph{Seminar on Fermat's Last Theorem}, CMS Conference Proceedings \textbf{17} (1995), 39--133.
\bibitem{Dumer} I.~I.~Dumer, \href{https://www.mathnet.ru/eng/ppi708}{Nonbinary codes with distances 4, 5, and 6 of cardinality greater than the BCH codes}, \emph{Probl. Peredachi Inf.} \textbf{24} (1988), no.~3, 42--54. English translation in \emph{Problems Inform. Transmission} \textbf{24} (1988), 205--214.
\bibitem{DL} Z.~Dvir and S.~Lovett, Subspace evasive sets, \emph{Proc. 44th ACM Symp. Theory of Computing} (2012), 351--358. \printdoi{10.1145/2213977.2214010}. \arx{1110.5696}.
\bibitem{GXY} V.~Guruswami, C.~Xing and C.~Yuan, Subspace designs based on algebraic function fields, \emph{Trans. Amer. Math. Soc.} \textbf{370} (2018), 8757--8775. \printdoi{10.1090/tran/7369}. \arx{1704.05992}.
\bibitem{KM} N.~M.~Katz and B.~Mazur, \emph{Arithmetic Moduli of Elliptic Curves}, Annals of Mathematics Studies \textbf{108}, Princeton University Press, 1985. \printdoi{10.1515/9781400881710}.
\bibitem{KST} T.~K\H{o}v\'ari, V.~T.~S\'os and P.~Tur\'an, On a problem of K.~Zarankiewicz, \emph{Colloq. Math.} \textbf{3} (1954), 50--57. \printdoi{10.4064/cm-3-1-50-57}.
\bibitem{LW} S.~Lang and A.~Weil, Number of points of varieties in finite fields, \emph{Amer. J. Math.} \textbf{76} (1954), 819--827. \printdoi{10.2307/2372655}.
\bibitem{Laz} R.~Lazarsfeld, \emph{Positivity in Algebraic Geometry I}, Ergebnisse der Mathematik \textbf{48}, Springer, 2004. \printdoi{10.1007/978-3-642-18808-4}.
\bibitem{LNZ} J.~Lim, J.~Nie and J.~Zeng, Evasive sets, twisted varieties, and container-clique trees, \emph{Forum Math. Sigma} \textbf{15} (2027), e11, published online 28 December 2026. \printdoi{10.1017/fms.2026.10345}. Conference version in \emph{Proc. SODA 2026}, 6199--6211. \printdoi{10.1137/1.9781611978971.221}. \arx{2507.07594v1}.
\bibitem{MS} M.~Musta\c{t}\u{a} and K.~Schwede, A Frobenius variant of Seshadri constants, \emph{Math. Ann.} \textbf{358} (2014), 861--878. \printdoi{10.1007/s00208-013-0976-4}. \arx{1203.1081}.
\bibitem{Q} B.~Quintero, Smaller exponential thresholds for Zarankiewicz, Tur\'an and multicolour Ramsey numbers, preprint (2026). \printdoi{10.5281/zenodo.25502630}.
\bibitem{Stacks} The Stacks Project Authors, \emph{The Stacks Project}, \href{https://stacks.math.columbia.edu/tag/0A48}{Tag 0A48}.
\bibitem{YD} S.~Yekhanin and I.~Dumer, Long nonbinary codes exceeding the Gilbert--Varshamov bound for any fixed distance, \emph{IEEE Trans. Inform. Theory} \textbf{50} (2004), 2357--2362. \printdoi{10.1109/TIT.2004.834744}. \arx{cs/0406039}.
\end{thebibliography}
\end{document}